\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,longtable,array,calc,graphicx}
\usepackage[margin=25mm]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{xurl}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\begin{document}
\begin{center}\Large\bfseries A Counterexample to Strassen's Direct Sum Conjecture over the Binary Field\par\medskip\large\normalfont Siyuan Li\end{center}
\textbf{Abstract.} We disprove the binary-field version of Strassen's direct sum conjecture for third-order tensor rank. Building on the framework of Shitov (2019), we develop a transposed grid construction yielding two tensors over $\mathbb F_2$, each of rank 2,960,893, whose direct sum has rank at most 5,921,784. The construction and rank bounds are formally verified in Lean 4.

\section{1. Result and notation}\label{result-and-notation}

Let \(F=\mathbb F_2\) and write \([a]=\{0,\ldots,a-1\}\). We index each axis by a finite set and write \(e_i\) for a standard basis vector on the relevant axis. For a list of length \(b\), written \(x=((a_t,b_t,c_t))_{t\in[b]}\), define its value by

\[
 L(x)=\sum_{t\in[b]}a_t\otimes b_t\otimes c_t,\qquad
 L(x)(i,j,k)=\sum_{t\in[b]}a_t(i)b_t(j)c_t(k).
\]

All factors are vectors over \(F\). We allow zero vectors and take the empty sum to be zero. We define \(R(T)\) as the minimum length of a list with value \(T\). The direct sum concatenates the two blocks along each of the three axes. When all three indices belong to the same block, the entry is that of the block. The other six mixed blocks are zero. Each vector in a joint list may have components in both blocks.

\textbf{Theorem.} In Section 5 we define two tensors \(A_1,A_2\), both of dimensions

\[
 (128282,\ 2821764,\ 2960738).
\]

The two individual lists in Section 5 are shortest decompositions of their respective blocks. The joint list in Section 6 gives

\[
\begin{aligned}
 R(A_1)&=R(A_2)=2960893,\\
 R(A_1\oplus A_2)&\le 5921784 < 5921786 = R(A_1)+R(A_2).
\end{aligned}
\]

Thus ordinary tensor rank over \(F\) is not additive under direct sums.

Throughout, we fix

\[
 n=22,\quad p=110,\quad q=264,\quad d=q+1=265,\quad r=n^2+2n=528.
 \tag{1}
\]

Write \(\mathcal I=[n]\times[n]\) and \(m=|\mathcal I|=484\). Identify \(w=(a,b)\in\mathcal I\) with the index \(na+b\) and write \(E_w=e_a\otimes e_b\) for the corresponding matrix unit. We call a tensor of dimensions \(n\times n\times p\) a \emph{core tensor}. For a core tensor \(T\), write \(T_k=(T(i,j,k))_{i,j\in[n]}\) and let \(T(w,:)\) denote the entire output vector at position \(w\). The transpose \(T^\top\) interchanges only the first two axes.

We order disjoint unions as written and Cartesian products lexicographically, with the last index varying fastest. We concatenate binary arrays in this order and compare bits using \(0<1\). We encode a list in order of term index, then factor within the term, then coordinate within the vector. Extension by zero retains the original values at the designated coordinates and fills all other positions with zeros. Applying linear maps to the three factors term by term cannot increase the list length. Hence invertible linear maps and extension by zero both preserve rank, since in the latter case we can restrict back to the original coordinates. Interchanging two axes also preserves rank, as we can interchange the corresponding factors term by term.

\section{2. Using a transposed grid to confine corrections to the output axis}\label{using-a-transposed-grid-to-confine-corrections-to-the-output-axis}

Start with two \(n\times n\times p\) arrays \(U,V\), whose values we will specify below. Each axis has two sides. Write \(e_{s,a}\) for a standard basis vector on side \(s\) of the relevant axis. Set \(z_{ab}=(U(a,b,:),V(a,b,:))\) and list \(r\) terms in the following three groups, in order.

\[
\begin{aligned}
 &(e_{1,a}+e_{2,b})\otimes(e_{1,b}+e_{2,a})\otimes z_{ab}
 &&((a,b)\in\mathcal I),\\
 &e_{1,a}\otimes e_{2,a}\otimes\sum_b z_{ab}
 &&(a\in[n]),\\
 &e_{2,b}\otimes e_{1,b}\otimes\sum_a z_{ab}
 &&(b\in[n]).
\end{aligned}
\tag{2}
\]

The first group pairs \((a,b)\) on the left with \((b,a)\) on the right in a single outer product. On expansion, the only contributions with inputs on different sides involve \(e_{1,a}\otimes e_{2,a}\) and \(e_{2,b}\otimes e_{1,b}\), with the row sums and column sums as their respective coefficients. The last two groups cancel these contributions one by one. The table shows all eight blocks, with rows indexed by the sides of the first two axes and columns by the side of the third.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
First axis, second axis
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Third axis on the left
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Third axis on the right
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Left, left & \(U\) & \(V\) \\
Left, right & \(0\) & \(0\) \\
Right, left & \(0\) & \(0\) \\
Right, right & \(U^\top\) & \(V^\top\) \\
\end{longtable}

Write

\[
 (T_1,B_1)=(U,V),\qquad (T_2,B_2)=(V,U),\qquad
 \sigma_1 X=X,\qquad \sigma_2 X=X^\top .
\]

When both inputs are on side \(s\), the output on that side is \(\sigma_s T_s\), and the opposite side receives the extra output \(\sigma_s B_s\). We choose the data below for the untransposed pair \((T_s,B_s)\) and apply \(\sigma_s\) only at the end.

\textbf{Choosing the cores.} Let \(\mathcal L_q\) be the set of all lists of length \(q\) for core tensors. For \(H\in F^{p\times p}\), write \((HB)_k=\sum_l H_{kl} B_l\). Use \((i,j,k)\) order to encode \(U\), followed by \(V\) encoded in the same order. Choose the lexicographically first ordered pair satisfying

\[
 \forall s\in\{1,2\},\ \forall H\in F^{p\times p},\quad
 \forall y\in\mathcal L_q,\qquad
 T_s+HB_s\ne L(y).
 \tag{3}
\]

The equality test runs over all coordinates. Every shorter list can be padded with zero terms to length \(q\), so (3) rules out every representation with at most \(q\) terms.

For fixed \(s,H,y,B_s\), an equality violating (3) uniquely determines \(T_s\) and hence \((U,V)\). Thus the number of ordered pairs that fail the condition on this side is at most

\[
 2^{p^2+q(2n+p)+n^2p}=2^{12100+40656+53240}=2^{105996}.
\]

Both sets of bad pairs contain the all-zero pair. Their union therefore has size strictly less than \(2^{105997}\), whereas there are \(2^{106480}\) ordered pairs in all. This proves that the chosen cores exist. Formula (2) covers both sides with \(528\) terms. By (3), even if we modify each slice of \(T_s\) independently by adding an arbitrary linear combination of the slices of \(B_s\), the resulting tensor still requires at least \(265\) terms.

\section{3. Fixing the minimum rank after correction at 265}\label{fixing-the-minimum-rank-after-correction-at-265}

Apply the construction in this section separately to the two ordered pairs \((T,B)=(U,V),(V,U)\). Let \(P\) be a linear map on the space of \(n\times n\) matrices. We specify it by the images \(P E_w\), a total of \(m\) matrices. Its action on a matrix \(X\) and on a tensor \(C\) is given by

\[
 PX=\sum_{w\in\mathcal I}X(w)\,P E_w,\qquad (PC)_k=P(C_k).
\]

Consider all triples \((P,C,x)\) in which \(C\) is an \(n\times n\times p\) correction tensor and \(x\) is a list of length \(d\) for a core tensor. Concatenate the bit strings for \(P,C,x\) in that order. For \(P\), use \((w_1,w_2,i,j)\) order for the entries \((P E_w)(i,j)\). For \(C\), use \((k,w_1,w_2)\) order for the entries \(C_k(w)\). Encode \(x\) in the list order of Section 1. Choose the first triple satisfying

\[
\begin{aligned}
 PB&=B,\quad PC=C,\quad P^2=P,\quad L(x)=T+PC,\\
 T+PA&\ne L(y)\quad (\forall A\in F^{n\times n\times p},\ \forall y\in\mathcal L_q).
\end{aligned}
\tag{4}
\]

We encode \(A\) in the same way as \(C\). We now prove that this finite selection procedure always succeeds.

\textbf{Existence.} Adjoin matrix units one at a time to \(\mathcal W_0=\operatorname{span}\{B_k:k\in[p]\}\) by setting

\[
 \mathcal W_h=\mathcal W_0+\operatorname{span}\{E_j:0\le j<h\},\qquad 0\le h\le m .
\]

For each of these spaces \(\mathcal W_h\), ask whether there exists a tensor \(Z\) with all its slices in the space and with \(R(T+Z)\le q\). For \(h=0\), condition (3) rules this out, since the possible tensors \(Z\) are precisely those of the form \(HB\). For \(h=m\), we may take \(Z=T\). Choose the first feasible \(h\ge1\) and fix a corresponding \(Z\). Expanding slice by slice gives

\[
 Z=C+E_{h-1}\otimes v,\qquad C_k\in \mathcal W_{h-1},\quad v\in F^p.
\]

Pad a decomposition of \(T+Z\) to \(q\) terms with zeros and append the single term \(E_{h-1}\otimes v\). This gives a list for \(T+C\) of length \(d\), since a matrix unit is an outer product. By minimality of \(h\), adding matrices from \(\mathcal W_{h-1}\) independently to the slices of the original tensor can never yield a tensor representable by \(q\) terms. Extend a basis of \(\mathcal W_{h-1}\) to a basis of the whole matrix space. Acting as the identity on the original basis and sending the added basis vectors to zero defines a projection \(P\). Its image is \(\mathcal W_{h-1}\), and it fixes every slice of \(B,C\). Hence this projection, together with the above \(C\) and list, satisfies (4).

The initial segment of matrix units used above serves only to prove existence. From now on we always use the triples chosen in (4) by lexicographic order of their bit strings. Denote them by \((P_s,C_s,x_s)\). Let \(W_s=\operatorname{im}P_s\). Idempotence implies that \(P_s\) acts as the identity on \(W_s\), so the corrections with all slices in \(W_s\) are precisely the tensors of the form \(P_s A\). In particular,

\[
 \min_{Z_k\in W_s\ (k\in[p])}R(T_s+Z)=d,\qquad
 L(x_s)=T_s+C_s,\qquad (B_s)_k,(C_s)_k\in W_s .
 \tag{5}
\]

\section{4. Associating a fixed number of linearly independent outer products with each correction space}\label{associating-a-fixed-number-of-linearly-independent-outer-products-with-each-correction-space}

The construction in this section is the same on both sides. Fix a side \(s\) for now and write \(P=P_s,\ W=W_s,\ \sigma=\sigma_s\). First double the number of columns by concatenating two matrices horizontally to define

\[
 M_w=\bigl(\sigma(P E_w),\ \sigma(E_w+P E_w)\bigr)
 \in F^{n\times 2n}\qquad (w\in\mathcal I).
 \tag{6}
\]

On the second side, transpose each half separately, keeping the labels \(w\) in their original order. Adding the two halves gives \(\sigma E_w\), so these \(m\) matrices are linearly independent. Their first halves all belong to \(\sigma W\), and

\[
 \sum_w X(w) M_w=(\sigma X,0)\qquad (X\in W).
 \tag{7}
\]

This follows from \(PX=X\). Thus we need not compute the dimension of \(W\) in advance.

\textbf{Coordinates and outer products.} After the \(n\) original coordinates on the first axis, append coordinates \((w,i)\in\mathcal I\times[d]\) with corresponding standard basis vectors \(u_{wi}\). After the \(2n\) coordinates on the second axis, append coordinates \((w,i,c)\in\mathcal I\times[d]\times[n]\) with corresponding standard basis vectors \(v_{wic}\). The first \(n\) columns on the second axis are the original coordinates. In the integer numbering of \(w\), the coordinates of \(u_{wi}\) and \(v_{wic}\) are \(n+dw+i\) and \(2n+(dw+i)n+c\), respectively. Write \(m_{wc}\) for the row of \(M_w\) with index \(c\). Extend all vectors by zero at the remaining positions. List the matrices \(Q_\tau=f_\tau\otimes g_\tau\) in the following three groups, in order. The first and second factors in each formula give \(f_\tau,g_\tau\), respectively.

\[
\begin{aligned}
 \mathsf R_{wc}&=e_c\otimes\left(m_{wc}+\sum_i v_{wic}\right),\\
 \mathsf S_{wi}&=u_{wi}\otimes\sum_c v_{wic},\\
 \mathsf H_{wic}&=(e_c+u_{wi})\otimes v_{wic}.
\end{aligned}
\tag{8}
\]

Order each group lexicographically by the displayed subscripts. Let \(\tau\) be the zero-based index in the list and let \(w(\tau)\) denote the corresponding label \(w\). The indices in the three groups are, respectively,

\[
 nw+c,\qquad mn+dw+i,\qquad mn+md+(dw+i)n+c .
\]

The total number is

\[
 D=m(n+d+dn)=10648+128260+2821720=2960628 .
 \tag{9}
\]

For each \(w\), the sum of all matrices with that label is the extension by zero of \(M_w\), since \(e_c\otimes v_{wic}\) and \(u_{wi}\otimes v_{wic}\) each occur twice. Moreover, all \(D\) matrices are linearly independent. Indeed, suppose a linear combination vanishes. Reading off its entries at \((e_c,v_{wic})\) and \((u_{wi},v_{wic})\) forces the coefficients of \(\mathsf R_{wc}\) and \(\mathsf S_{wi}\), respectively, to equal the coefficient of \(\mathsf H_{wic}\). Here we use basis vectors to denote their coordinates. As we range over all \(i,c\), we see that all coefficients for the same \(w\) are equal. Substitution yields a vanishing linear combination of the matrices \(M_w\), so all coefficients are zero.

\textbf{Lower bound under correction.} Let \(\bar T_s\) denote the extension by zero of \(\sigma_s T_s\) to the two enlarged input axes, with the third axis still indexed by \([p]\). For arbitrary \(b_\tau\in F^p\), we have

\[
 R\left(\bar T_s+\sum_{\tau\in[D]} Q_\tau\otimes b_\tau\right)\ge d.
 \tag{10}
\]

Suppose the tensor in parentheses has a decomposition of length \(a<d\). Fix \(w\) and denote the coefficient vectors in the three groups of (8) by \(\alpha_c,\beta_i,\gamma_{ic}\). At the input coordinates \((u_{wi},v_{wjc})\), retain the entire output vector. The core and all other labels contribute zero here, so (8) gives

\[
 \begin{cases}
 \beta_i+\gamma_{ic},&i=j,\\
 0,&i\ne j.
 \end{cases}
\]

Form a matrix with rows indexed by \(i\) and columns by \((j,c,k)\), where \(k\) is the output coordinate. Each term in the decomposition contributes at most one outer product to this matrix, so the row space has dimension at most \(a\). The rows have pairwise disjoint supports, so the nonzero rows are linearly independent. Since there are \(d>a\) rows, there is a row \(i_w\) such that for every \(c\) we have \(\gamma_{i_w,c}=\beta_{i_w}\).

Choose such a row separately for each \(w\). Apply the following maps simultaneously for all labels. On the first axis, fix the original coordinates and send all \(u_{wi}\) to zero. On the second axis, fix the first \(2n\) coordinates, send \(v_{w,i_w,c}\) to \(m_{wc}\), and send all other added basis vectors to zero. In (8), the \(\mathsf R\) terms vanish because the second factor becomes \(m_{wc}+m_{wc}\), and the \(\mathsf S\) terms vanish because the first factor becomes zero. The surviving \(\mathsf H\) terms with label \(w\) sum to \(M_w\otimes\beta_{i_w}\). Restrict the second axis to its first half and then undo \(\sigma_s\) on the two input axes. This gives \(T_s\) plus a correction with every slice in \(W_s\). The list still has length at most \(a\), contradicting (5). This proves (10).

\section{5. All entries and shortest lists for the two blocks}\label{all-entries-and-shortest-lists-for-the-two-blocks}

Restoring the side index, write (8) as \(Q_{s,\tau}=f_{s,\tau}\otimes g_{s,\tau}\). On the third axis, follow the original \(p\) coordinates with \(D\) additional coordinates. Each side has dimensions

\[
 (M,N,K)=(n+md,\ 2n+mdn,\ p+D)
 =(128282,\ 2821764,\ 2960738).
\]

Define

\[
 A_s(a,b,k)=
 \begin{cases}
 \bar T_s(a,b,k),&k<p,\\
 f_{s,\tau}(a)g_{s,\tau}(b),&k=p+\tau,\quad \tau\in[D].
 \end{cases}
 \tag{11}
\]

\textbf{Individual lists.} Start with the list \(x_s\) chosen in (4), which has \(d\) terms. On the first side, keep the original order of the factors. On the second side, interchange the two input factors in each term. Place each factor in the original coordinates of the corresponding axis on its side and extend it by zero. Then, in increasing order of \(\tau\), append the following \(D\) terms.

\[
 f_{s,\tau}\otimes g_{s,\tau}\otimes
 \left(e_{p+\tau}+\sum_{k\in[p]}(C_s)_k(w(\tau))e_k\right).
 \tag{12}
\]

The new output coordinates give exactly the \(D\) slices specified in (11). At an original output coordinate \(k\), group the terms of (12) by \(w\). Summing each group as in (8) and applying (7) gives the extension by zero of \(\sigma_s((C_s)_k)\), since \((C_s)_k\in W_s\). This cancels the identical correction from the first \(d\) terms. Only \(\bar T_s\) remains on the original output coordinates, including the zeros at the added input coordinates.

\textbf{Optimality.} Take any decomposition of \(A_s\) into \(b\) terms and write its third factors as \((y_t,z_t)\in F^p\oplus F^D\). The vectors \(z_t\) must span \(F^D\). Otherwise a nonzero linear functional vanishes on all of them. Contracting the \(D\) new output slices with this functional would give a nontrivial vanishing linear combination of the matrices in (8). Thus we can choose \(D\) terms for which the corresponding \(z_t\) form a basis. Define a linear map \(J:F^D\to F^p\) by prescribing \(Jz_t=y_t\) on these basis vectors. Replacing each third factor by \(y_t+Jz_t\) makes all \(D\) chosen terms vanish. By (11), the resulting tensor is exactly

\[
 \bar T_s+\sum_\tau Q_{s,\tau}\otimes J e_\tau ,
\]

Here \(e_\tau\) is a basis vector of \(F^D\). Inequality (10) gives \(b-D\ge d\). This argument allows the third factors of the original decomposition to mix old and new coordinates arbitrarily. Together with the individual lists, this gives

\[
 R(A_1)=R(A_2)=D+d=2960893.
 \tag{13}
\]

\section{6. The joint list and the saving in length}\label{the-joint-list-and-the-saving-in-length}

On each axis, list all coordinates of the left block before those of the right block. Let \(\iota_s\) denote the embedding by zero extension of side \(s\) into the corresponding axis. Start the joint list with the \(r\) terms of (2), placing each vector in the original coordinates of the two sides and filling the remaining positions with zeros. Next, taking the left side first and then the right, proceed in increasing order of \(\tau\) on each side and append \(D\) terms per side. With \(u=3-s\), the appended terms are

\[
 (\iota_s f_{s,\tau})\otimes(\iota_s g_{s,\tau})\otimes
 \left(\iota_s e_{p+\tau}+
       \sum_{k\in[p]}(B_s)_k(w(\tau))\,\iota_u e_k\right).
 \tag{14}
\]

Both (12) and (14) read the coefficients using the untransposed label \(w(\tau)\), including on the second side.

Each new output coordinate gives exactly the corresponding \(Q_{s,\tau}\) on its own side. At an original output coordinate \(k\) on the opposite side, sum the added terms with both inputs on side \(s\) by grouping them according to \(w\). Since \((B_s)_k\in W_s\), equations (7) and (8) show that the sum is the extension by zero of \(\sigma_s((B_s)_k)\). This cancels exactly the extra \(V\) or \(U^\top\) in the table in Section 2, leaving no residual terms even at the added input positions. The original output on the same side remains \(\bar T_s\). When the inputs are on different sides, each term of (14) vanishes, and the sum in (2) also vanishes. Thus all coordinates agree with \(A_1\oplus A_2\). The total length is

\[
 2D+r=5921784=2(D+d)-2.
\]

The theorem now follows from (13). \(\square\)

\section{7. Reading individual entries and the cost of the finite computation}\label{reading-individual-entries-and-the-cost-of-the-finite-computation}

\textbf{Cost of the selection rules.} Conditions (3) and (4) involve only finitely many bit operations. For arrays of the same shape, the indicator of equality can be written as \(\prod_i(1+X_i+Y_i)\). Products express finite conjunctions, and adding \(1\) expresses negation. If \(g(a)\) indicates whether candidate \(a\) in the ordered list qualifies, then any data bit \(v\) of the first qualifying candidate equals

\[
 \sum_a g(a)\,v(a)\prod_{b<a}(1+g(b)).
\]

Sections 2 and 3 each prove that at least one candidate qualifies, so exactly one term is selected. Equivalently, one can test the candidates in order and return the first that qualifies.

\begin{itemize}
\tightlist
\item
  Condition (3) has \(2^{106480}\) candidate pairs. Each pair requires at most \(2\cdot 2^{12100+40656}=2^{52757}\) equality tests on core tensors.
\item
  On each side, (4) has \(2^{328306}\) candidates, since \(P,C,x\) occupy \(m^2=234256\), \(mp=53240\), and \(d(2n+p)=40810\) bits, respectively. For each candidate, the first line requires only matrix multiplication and entrywise summation of one list. The second line requires at most \(2^{53240+40656}=2^{93896}\) equality tests on core tensors, covering all \(A\) and \(y\).
\item
  Each equality test on core tensors compares \(mp\) positions. Evaluating each entry term by term takes at most \(O(m+p+d)\) field operations. Checking \(P^2=P\) takes \(O(m^3)\) field operations in total. Thus an upper bound on the number of field operations for a naive sequential search is
\end{itemize}

\[
 O\left((2^{159237}+2\cdot 2^{422202})
       \bigl(m^3+mp(m+p+d)\bigr)\right).
\]

We give deterministic formulas and prove that the selection succeeds. We have not performed an exhaustive search on this scale. Once the data are chosen, each component in (8), (11), (12), and (14) requires only index tests and lookups in the fixed data. Each component of a correction vector in (2) requires summing at most \(n\) bits. No step requires finding a shortest list at the final dimensions.

\textbf{Lean definitions.} In the namespace \texttt{F2Algebra.Explicit.Example} of the accompanying Lean project, \texttt{left} and \texttt{right} correspond to (11), \texttt{x} and \texttt{y} to the two individual lists in Section 5, and \texttt{z} to the joint list obtained by concatenating (2) and (14).

\textbf{Entries that require no enumeration.} Each block has \(MNK=1071732469534812624\) positions. Outside the following two disjoint regions, the coordinates alone determine the entries in (11).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.4286}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5714}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Region
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Number of positions
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Core on the original inputs and outputs & \(n^2p=53240\) \\
In each \(\mathsf R_{wc}\) slice, row \(c\), first \(2n\) columns & \(mn\cdot 2n=468512\) \\
\end{longtable}

The fraction of positions in these two regions combined is only \(521752/(MNK)=1/2054103232062\). Outside them, the three groups \(\mathsf R,\mathsf S,\mathsf H\) contain \(mdn,mdn,2mdn\) entries equal to \(1\), respectively, for a total of \(11286880\). All remaining entries are zero. For example, on each side we have

\[
 A_s(0,44,110)=1,\qquad A_s(0,45,110)=0,\qquad
 A_s(M-1,N-1,K-1)=1 .
\]

The first two entries come from \(\mathsf R_{(0,0),0}\), and the last comes from \(\mathsf H_{(21,21),264,21}\). In the last term of each individual list, all three factors take the value \(1\) at the last coordinate of their respective axes. The last term of the joint list has the same property at the last coordinate of each axis on the right.

\textbf{A note on lexicographic order.} The count also determines some core bits directly. Under the encoding in (3), the number of candidate pairs whose first \(483\) bits are all zero is exactly \(2^{106480-483}=2^{105997}\), which exceeds the total number of bad pairs. Hence the first \(483\) bits of the first qualifying pair must all be zero. In particular, \(U(0,4,k)=0\) for \(0\le k<43\).

\section{Origins and scope of the method}\label{origins-and-scope-of-the-method}

The first group in (2) uses a transposition trick proposed by a collaborating research agent. The lead research agent added the second and third groups, a total of \(2n\) row and column correction terms, to cancel all four blocks in which the inputs lie on different sides. This is why the construction needs to handle slices in only one direction.

\begin{itemize}
\tightlist
\item
  V. Strassen, \href{https://doi.org/10.1515/crll.1973.264.184}{\emph{Vermeidung von Divisionen}}, \emph{J. reine angew. Math.} \textbf{264} (1973), 184--202. On \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN243919689_0264/LOG_0016.pdf\#page=4}{p. 186, the first paragraph of §2} assumes an infinite base field. On pp. 193--194, §4, Definition 1, \href{https://gdz.sub.uni-goettingen.de/download/pdf/PPN243919689_0264/LOG_0016.pdf\#page=12}{Satz 2(iii) and Vermutung 3} introduce rank and the direct sum problem. Here we give a negative answer to that problem over the binary field.
\item
  Y. Shitov, \href{https://doi.org/10.4310/ACTA.2019.v222.n2.a3}{\emph{Counterexamples to Strassen's direct sum conjecture}}, \emph{Acta Math.} \textbf{222} (2019), 363--379. On pp. 367--368, Lemma 3, Claims 5--6, and Theorem 7 give the strategy of eliminating mixed blocks by modifying slices and appending new ones. On p. 367, Theorem 4 assumes an infinite field. On p. 376, the opening paragraph of §4 discusses a counting approach for finite fields. Here we carry out the counting and substitution directly over the binary field.
\end{itemize}

These references give the origin of the problem and the strategy. The theorem gives the exact ordinary ranks of the two blocks and a specific decomposition of their direct sum. We do not determine the minimum rank of the direct sum or the smallest dimensions of a counterexample.

\par\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. Codex agents developed the construction and corrections, wrote the proof and formalized it in Lean. An agent in Antigravity proposed pairing grid positions by transposition. The result concerns ordinary tensor rank over the binary field. AI also assisted with preparation of this edition. Review to date was internal. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/strassen-f2-counterexample/tree/a6ebb56925d8d37eb73c51660776a58335b5d2be}{Public project materials, revision \texttt{a6ebb56925}.}\par\endgroup
\end{document}